\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=30mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Daugavet renormings via poor subspaces},
  pdfsubject={Daugavet quotients, poor subspaces and the James space},
  pdfkeywords={Daugavet property, poor subspace, quotient space, James space}
}
\author{Samir Hamad}
\address{Mathematisches Seminar, Christian-Albrechts-Universit\"at zu Kiel, Kiel, Germany}
\email{hamad@math.uni-kiel.de}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\N}{\mathbb{N}}
\newcommand{\DPr}{\mathrm{DPr}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\Slice}{\operatorname{Slice}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title[Daugavet renormings via poor subspaces]
{Daugavet renormings via poor subspaces}

\date{November 2026}

\begin{document}

\begin{abstract}
Let $Y$ be a separable Banach space with the Daugavet property
containing a complemented copy of $\ell_1$. We prove that
$Y\oplus_1 E$ admits an equivalent norm with the Daugavet property
for every separable Banach space $E$. We also construct a subspace
of $C[0,1]$ isomorphic to the James space such that the corresponding
quotient fails the Daugavet property.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

A Banach space $X$ has the \emph{Daugavet property}, written
$X\in\DPr$, if every rank-one operator $T:X\to X$
satisfies the Daugavet equation
\[
  \|\Id+T\|=1+\|T\|.
\]

Every separable Banach space containing an isomorphic copy of
$C[0,1]$ admits an equivalent norm with the Daugavet property
\cite[Corollary~8.4.12]{KMRW2025}.
We obtain such renormings for direct sums by taking quotients
by poor subspaces. Recall that a closed subspace $M$ of a
Daugavet space $X$ is called \emph{poor} if $X/R$ has the
Daugavet property for every closed subspace $R\subset M$
\cite{KSW2008}. Every closed subspace of a poor subspace is poor in the same
ambient space. Our first main result is the following.

\begin{theorem}\label{thm:main}
Let $Y$ be a separable Banach space with the Daugavet property
containing a complemented subspace isomorphic to $\ell_1$.
Then there exists a complemented poor subspace $M\subset Y$,
isomorphic to $\ell_1$, such that, for every separable Banach
space $E$, there is a closed subspace $R\subset M$ satisfying
\[
  Y/R\cong Y\oplus_1 E.
\]
Consequently, $Y\oplus_1 E$ admits an equivalent norm with the
Daugavet property for every separable Banach space $E$.
\end{theorem}

Theorem~\ref{thm:quotient-characterization} shows that the existence
of a complemented copy of $\ell_1$ is also necessary for realizing
all separable direct-sum extensions as quotients of $Y$.

Our second result concerns a limitation of quotient permanence.
If $X$ has the Daugavet property and $Z\subset X$ is reflexive,
then $X/Z$ has the Daugavet property
\cite[Corollary~5.9]{KSW2008}.
Quasilacunary M\"untz spaces provide non-poor copies of $c_0$
in $C[0,1]$ \cite[Corollary~3.3]{Hamad2026}, showing that
a subspace with separable dual need not be poor. We show that even separability of the bidual does not suffice:
we construct a subspace $Z\subset C[0,1]$ isomorphic to the
James space such that $C[0,1]/Z$ fails the Daugavet property.
Thus $Z$ is non-poor despite having separable bidual and being
quasireflexive of order one.

\begin{theorem}\label{thm:quotient}
For every $0<\eta<1$, there is a closed subspace
$Y\subset C[0,1]$ isomorphic to the
James space $J$ such that $Q=C[0,1]/Y$ admits a rank-one
projection $P$ satisfying
\[
  \|P\|=1,\qquad \|\Id_Q-P\|\le 1+\eta<2.
\]
In particular, $Y$ is quasireflexive of order one and $Q$ does not
have the Daugavet property.
\end{theorem}

\section{Preliminaries}\label{sec:preliminaries}

For $x^*\in S_{X^*}$ and $\varepsilon>0$, put
\[
 \Slice(B_X,x^*,\varepsilon)
 =
 \{x\in B_X:x^*(x)>1-\varepsilon\}.
\]
We have the following standard characterization of the
Daugavet property \cite[Lemma~2.2]{KSSW2000}:
\begin{equation}\label{eq:slice-criterion}
\begin{gathered}
 X\in\DPr
 \quad\Longleftrightarrow\quad
 \text{for every }x\in S_X,\ \varepsilon>0,
 \text{ and every slice }S\subset B_X,\\
 \text{there is }u\in S\text{ such that }\|x+u\|>2-\varepsilon.
\end{gathered}
\end{equation}

The finite-dimensional version of this characterization will be
used repeatedly.

\begin{lemma}{\cite[Lemma~2.8]{KSSW2000}}\label{lem:finite-dimensional}
Let $X$ have the Daugavet property,
let $F\subset X$ be finite-dimensional,
and let $0<\delta<1$.
Define
\[
 \U(F,\delta)
 =
 \left\{
 u\in S_X:
 \|v+\lambda u\|
 \ge (1-\delta)(\|v\|+|\lambda|)
 \text{ for all }v\in F,\ \lambda\in\mathbb{R}
 \right\}.
\]
Every slice of $B_X$ meets $\U(F,\delta)$. Moreover,
\[
  \overline{\conv} \, \U(F,\delta)=B_X.
\]
\end{lemma}

We will also use the following elementary form of quotient
universality of $\ell_1$.

\begin{lemma}{\cite[Theorem~5.9]{FHHMPZ2001}}\label{lem:metric-quotient}
For every nonzero separable Banach space $F$ there exists
a bounded linear surjection $q:\ell_1\to F$ such that
\begin{equation}\label{eq:metric-quotient}
 \|f\|=\inf\{\|a\|_1:a\in\ell_1,\ qa=f\}
 \qquad(f\in F).
\end{equation}
In particular, $\|q\|=1$.
\end{lemma}

\section{Poor copies of \texorpdfstring{$\ell_1$}{ell1}}\label{sec:poor}

Every Banach space with the Daugavet property contains an
isomorphic copy of $\ell_1$ \cite[Theorem~2.9]{KSSW2000}.
The following theorem shows that, in the separable case,
one can choose a copy that is poor
in the ambient space.

\begin{theorem}\label{thm:poor-copy}
Let $X$ be a separable Banach space with the
Daugavet property, and let $0<\rho<1$.
There exists a sequence $(x_n)\subset S_X$ such that
\begin{equation}\label{eq:ell1-estimate}
 (1-\rho)\sum_n|a_n|
 \le
 \left\|\sum_na_nx_n\right\|
 \le
 \sum_n|a_n|
\end{equation}
for every finitely supported scalar sequence $(a_n)$, and
\[
 L=\overline{\spn}\{x_n:n\in\N\}
\]
is poor in $X$. Moreover, at each stage $n$, the vector $x_n$ can be chosen
in any prescribed nonempty slice of $B_X$.
\end{theorem}

\begin{proof}
Choose a norm-dense sequence $(d_i)\subset B_X$.
Let $(\delta_n)\subset(0,1/4)$ satisfy
\[
  \sum_{n=1}^{\infty}\delta_n<\rho,
\]
and set
\[
 c=\prod_{n=1}^{\infty}(1-\delta_n)>1-\rho,
 \qquad
 b_n=\prod_{m=n}^{\infty}(1-\delta_m).
\]
Then $b_n\to1$.

We construct $x_n\in S_X$ and finite subsets $W_{n,i}\subset S_X$,
where $1\le i\le n$.
Suppose all choices before stage $n$ have been made.
Put
\[
 F_n=
 \spn\left(
 \{d_1,\ldots,d_n\}
 \cup\{x_1,\ldots,x_{n-1}\}
 \cup
 \bigcup_{m<n}\ \bigcup_{i\le m}W_{m,i}
 \right).
\]
By Lemma~\ref{lem:finite-dimensional}, choose
\[
 x_n\in\U(F_n,\delta_n).
\]
If a nonempty slice has been prescribed at this stage,
choose $x_n$ in that slice as well.

Define
\[
 D_n=\spn\{d_1,\ldots,d_n\},
 \qquad
 G_n=D_n+\spn\{x_1,\ldots,x_n\}.
\]
For every $i\le n$, Lemma~\ref{lem:finite-dimensional}
provides a finite set
\[
 W_{n,i}\subset\U(G_n,\delta_n)
\]
and a vector $w_{n,i}\in\conv W_{n,i}$ such that
\begin{equation}\label{eq:conv-approximation}
  \|d_i-w_{n,i}\|<\delta_n.
\end{equation}
This completes the induction.

Repeated use of the defining inequality for $x_n$ gives
\[
 \left\|\sum_{n=1}^{N}a_nx_n\right\|
 \ge
 \left(\prod_{n=1}^{N}(1-\delta_n)\right)
 \sum_{n=1}^{N}|a_n|
 \ge c\sum_{n=1}^{N}|a_n|.
\]
The upper estimate in \eqref{eq:ell1-estimate} follows from
$\|x_n\|=1$.
Thus $(x_n)$ is equivalent to the canonical basis of $\ell_1$,
and every $z\in L$ has a unique representation
$z=\sum_{m=1}^{\infty}a_mx_m$ with $(a_m)\in\ell_1$.

We prove that for every $n$, every $i\le n$,
and every $u\in W_{n,i}$,
\begin{equation}\label{eq:uniform-L-estimate}
  \|a+z+u\|\ge b_n\bigl(1+\|a+z\|\bigr)
  \qquad(a\in D_n,\ z\in L).
\end{equation}
Fix such $n,i,u,a,z$, and write
\[
 z=z_{\le n}+z_{>n}
 =
 \sum_{m\le n}a_mx_m+\sum_{m>n}a_mx_m.
\]
For $m>n$, the space $F_m$ contains $D_n$, the vector $u$,
and $x_1,\ldots,x_{m-1}$.
Iterating the defining inequality for $x_m$, first for finite
tails and then passing to the limit, yields
\[
 \|a+z+u\|
 \ge
 \left(\prod_{m>n}(1-\delta_m)\right)
 \left(
   \|a+z_{\le n}+u\|+\sum_{m>n}|a_m|
 \right).
\]
Since $u\in\U(G_n,\delta_n)$ and $a+z_{\le n}\in G_n$,
the right-hand side is at least
\[
 b_n\left(
  1+\|a+z_{\le n}\|+\sum_{m>n}|a_m|
 \right)
 \ge b_n\bigl(1+\|a+z\|\bigr).
\]
This proves \eqref{eq:uniform-L-estimate}.
Taking $a=0$ and the infimum over $z\in L$ gives
$\operatorname{dist}(u,L)\ge b_n>0$. 

Let $R\subset L$ be an arbitrary closed subspace, and let
$Q_R:X\to X/R$ be the quotient map.
We verify \eqref{eq:slice-criterion} in $X/R$.
Fix
\[
 \xi\in S_{X/R},\qquad
 \varphi\in S_{(X/R)^*},\qquad
 \alpha>0,\qquad 0<\varepsilon<1.
\]
Choose $x\in X$ with $Q_Rx=\xi$, and put
$f=\varphi Q_R\in S_{X^*}$.
Choose $i$ such that
\[
 f(d_i)>1-\alpha/2.
\]
Fix $0<\eta<\varepsilon/4$.
Since $\bigcup_nD_n$ is dense in $X$, choose $n_0$ and
$a\in D_{n_0}$ with $\|x-a\|<\eta$.
Now take $n\ge\max\{i,n_0\}$ so large that
\[
 \delta_n<\alpha/2,
 \qquad
 b_n>1-\varepsilon/4.
\]
By \eqref{eq:conv-approximation},
\[
 f(w_{n,i})
 >
 f(d_i)-\delta_n
 >
 1-\alpha.
\]
Hence some $u\in W_{n,i}$ satisfies
$f(u)>1-\alpha$.
In particular,
\[
 Q_Ru\in\Slice(B_{X/R},\varphi,\alpha).
\]

For every $r\in R$, estimate \eqref{eq:uniform-L-estimate} gives
\begin{align*}
 \|x+r+u\|
 &\ge \|a+r+u\|-\eta\\
 &\ge b_n\bigl(1+\|a+r\|\bigr)-\eta\\
 &\ge b_n\bigl(1+\|x+r\|\bigr)-(1+b_n)\eta\\
 &\ge 2b_n-(1+b_n)\eta.
\end{align*}
Taking the infimum over $r\in R$, we obtain
\[
 \|\xi+Q_Ru\|
 \ge 2b_n-(1+b_n)\eta
 >2-\varepsilon.
\]
Therefore $X/R\in\DPr$.
Since $R$ was arbitrary, $L$ is poor in $X$.
\end{proof}

\section{Complemented poor copies}\label{sec:complemented}

We use the following standard factorization result for operators
with values in $\ell_1$.

\begin{lemma}{\cite[Corollary~5.5]{Laustsen2001}}\label{lem:extraction}
Let $W$ be a Banach space and let $S:W\to\ell_1$ be a bounded
noncompact operator. Then there exist bounded operators
$V:\ell_1\to W$ and $U:\ell_1\to\ell_1$ such that
\[
  USV=\Id_{\ell_1}.
\]
\end{lemma}

\begin{theorem}\label{thm:complemented-poor}
Let $X$ be a separable Banach space with the Daugavet property.
If $X$ contains a complemented copy of $\ell_1$, then it contains
a complemented poor subspace isomorphic to $\ell_1$.
\end{theorem}

\begin{proof}
Since $X$ contains a complemented subspace isomorphic to $\ell_1$, there exist bounded operators
\[
 J_0:\ell_1\to X,
 \qquad
 T:X\to\ell_1,
 \qquad
 TJ_0=\Id_{\ell_1}.
\]
For every $k\in\N$,
\[
 \|T^*e_k^*\|
 \ge c:=\|J_0\|^{-1}>0.
\]

Carry out the construction of Theorem~\ref{thm:poor-copy},
with the following additional slice condition.
After choosing $x_1,\ldots,x_{n-1}$, select $k_n$
so large that
\[
 |(Tx_m)_{k_n}|<c/4
 \qquad(m<n).
\]
This is possible because $Tx_m\in\ell_1$.
The set
\[
 S_n=
 \{x\in B_X:(Tx)_{k_n}>c/2\}
\]
is a nonempty slice.
Choose $x_n\in S_n$ at stage $n$, as allowed by
Theorem~\ref{thm:poor-copy}.
Then
\[
 \|Tx_n-Tx_m\|_1>c/4
 \qquad(m<n).
\]

The resulting subspace
$L=\overline{\spn}\{x_n:n\in\N\}$ is poor in $X$.
Since $(Tx_n)$ is separated in norm, $T|_L:L\to\ell_1$ is
noncompact. By Lemma~\ref{lem:extraction}, there exist bounded
operators $V:\ell_1\to L$ and $U:\ell_1\to\ell_1$ with
$UTV=\Id_{\ell_1}$. Hence $V$ is bounded below, and
$P=VUT$ is a bounded projection from $X$ onto
$M=V(\ell_1)\subset L$. Thus $M$ is isomorphic to $\ell_1$,
complemented in $X$, and poor in $X$.
\end{proof}

\section{Daugavet quotients and renormings}\label{sec:renorming}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:complemented-poor}, choose a complemented
poor subspace $M\subset Y$ isomorphic to $\ell_1$.
Let $Z$ be a closed complement of $M$ in $Y$,
and fix an isomorphism $J:\ell_1\to M$.

Let $E$ be separable.
By Lemma~\ref{lem:metric-quotient}, choose a bounded surjection
\[
 q:\ell_1\to\ell_1\oplus_1 E
\]
and set $R=J(\ker q)$.
This is a closed subspace of $M$.
The map
\[
 z+Ja\longmapsto(z,qa)
\]
is a bounded surjection from $Y$ onto
$Z\oplus_1 (\ell_1\oplus_1 E)$ with kernel $R$.
Hence the open mapping theorem gives
\[
 Y/R
 \cong Z\oplus_1 \ell_1\oplus_1 E
 \cong Y\oplus_1 E.
\]
Since $M$ is poor, $Y/R$ has the Daugavet property.
Transporting that norm through the isomorphism gives an
equivalent Daugavet norm on $Y\oplus_1 E$.
\end{proof}

We now identify the exact hypothesis required by
the universal quotient realization in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:quotient-characterization}
Let $Y$ be a separable Banach space with the Daugavet property.
The following assertions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $Y$ contains a complemented subspace isomorphic to $\ell_1$.
 \item For every separable Banach space $E$ there exists a
       closed subspace $R\subset Y$ such that
       $Y/R\in\DPr$ and $Y/R\cong Y\oplus_1 E$.
 \item There exists a closed subspace $R\subset Y$ such that
       $Y/R\cong Y\oplus_1 \ell_1$.
\end{enumerate}
\end{theorem}

\begin{proof}
The implication (i)$\Rightarrow$(ii) follows from
Theorem~\ref{thm:main}, and (ii)$\Rightarrow$(iii) is immediate.

Assume (iii).
Composing the quotient map, the given isomorphism,
and the projection onto $\ell_1$ gives a bounded surjection
$T:Y\to\ell_1$.
The open mapping theorem provides vectors $y_n\in Y$ satisfying
\[
 Ty_n=e_n,
 \qquad
 \sup_n\|y_n\|<\infty.
\]
Thus
\[
 J:\ell_1\to Y,\qquad Ja=\sum_na_ny_n,
\]
is bounded and $TJ=\Id_{\ell_1}$.
It follows that $JT$ is a bounded projection onto
$J(\ell_1)\cong\ell_1$.
This proves (i).
\end{proof}

The complementability hypothesis in Theorem~\ref{thm:main} is
automatic for the following class of spaces.

\begin{corollary}\label{cor:L1}
Let $Y$ be a closed subspace of $L_1[0,1]$
which admits an equivalent norm with the Daugavet property.
Then $Y\oplus_1 E$ admits an equivalent Daugavet norm
for every separable Banach space $E$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:poor-copy}, applied to a Daugavet norm on $Y$,
shows that $Y$ contains $\ell_1$.
In particular, $Y$ is nonreflexive.
By the classical theorem of Kadec and Pe{\l}czy{\'n}ski,
every nonreflexive closed subspace of $L_1[0,1]$ contains
an $\ell_1$-subspace complemented in $L_1[0,1]$;
see \cite{Lewis1999}.
Restricting the projection gives a complemented copy in $Y$.
Complementability is unchanged by equivalent renorming,
so Theorem~\ref{thm:main} applies.
\end{proof}

\section{A quotient with a quasireflexive kernel}\label{sec:quotients}

 Recall that a Banach space \(Y\) is \emph{quasireflexive
of order one} if its canonical image in \(Y^{**}\) has codimension one.

We use the following realization of the real James space:
\begin{equation}\label{q:james}
 \begin{gathered}
 J=\{a=(a_k)\in c_0:\norm{a}_J<\infty\},\\
 \norm{a}_J=
 \sup_{\substack{m\ge2\\1\le p_1<\cdots<p_m}}
 \left(\sum_{j=1}^{m-1}
       \abs{a_{p_{j+1}}-a_{p_j}}^2\right)^{1/2}.
 \end{gathered}
\end{equation}
This is a separable Banach space with a shrinking canonical basis, and
it is quasireflexive of order one; see \cite[Section~5]{LPP20}.
Consequently, \(J^*\) and \(J^{**}\) are separable. Put
\[
 s_n=(\underbrace{1,\ldots,1}_{n\text{ terms}},0,0,\ldots).
\]
The definition of the norm gives
\begin{equation}\label{q:basic}
 \norm{s_n}_J=1,
 \qquad \norm{a}_\infty\le\norm{a}_J\quad(a\in J).
\end{equation}
Indeed, an increasing sequence of indices meets at most one jump of
\(s_n\); the second assertion follows by letting the later index tend
to infinity.

\begin{lemma}\label{q:operator}
The formula
\[
 (Ra)(t)=a_1t+\sum_{k=2}^{\infty}a_k(t^k-t^{k-1})
\]
defines a bounded linear operator \(R:c_0\to C[0,1]\) with
\(\norm{R}\le2\). It satisfies
\[
 (Ra)(0)=0,\qquad (Ra)(1)=a_1,\qquad (Rs_n)(t)=t^n.
\]
\end{lemma}

\begin{proof}
For \(M>N\ge1\) and \(0\le t\le1\),
\[
 \left|\sum_{k=N+1}^{M}a_k(t^k-t^{k-1})\right|
 \le\sup_{k>N}|a_k|\,(t^N-t^M)
 \le\sup_{k>N}|a_k|.
\]
Thus the series converges uniformly for every \(a\in c_0\), and its
sum is continuous. The same estimate, including the first term, yields
\(\norm{Ra}_\infty\le2\norm{a}_\infty\). The endpoint identities
follow by substitution, and \(Rs_n=t^n\) follows by telescoping.
\end{proof}

\begin{lemma}\label{q:peak}
For every \(h\in B_{C[0,1]}\),
\[
 \limsup_{n\to\infty}
 \sup_{0\le t\le1}\abs{h(t)-h(1)t^n}\le1.
\]
\end{lemma}

\begin{proof}
Write \(\alpha=h(1)\). Given \(\varepsilon>0\), choose
\(r\in(0,1)\) such that \(\abs{h(t)-\alpha}<\varepsilon\)
for \(r\le t\le1\). On \([0,r]\),
\(\abs{h(t)-\alpha t^n}\le1+r^n\), whereas on \([r,1]\),
\[
 \abs{h(t)-\alpha t^n}
 \le\abs{h(t)-\alpha}+\abs{\alpha}(1-t^n)
 \le\varepsilon+1.
\]
Let \(n\to\infty\) and then \(\varepsilon\downarrow0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quotient}]
Fix \(0<\eta<1\). By the Banach--Mazur embedding theorem, there is
a linear isometry \(H:J\to C[0,1]\). Define \(F:J\to C[0,1]\) by
\begin{equation}\label{q:embedding}
 (Fa)(t)=
 \begin{cases}
  \eta(Ha)(3t),&0\le t\le\frac13,\\[1mm]
  \eta \cdot (2-3t)(Ha)(1),&\frac13\le t\le\frac23,\\[1mm]
  (Ra)(3t-2),&\frac23\le t\le1.
 \end{cases}
\end{equation}
Here \(R\) is restricted to \(J\) using \eqref{q:basic}.
The formulas agree at the endpoints of the three intervals, so \(Fa\)
is continuous. Moreover,
\begin{equation}\label{q:embedding-bounds}
 \eta\norm{a}_J\le\norm{Fa}_\infty\le2\norm{a}_J.
\end{equation}
Hence \(F\) is an isomorphic embedding with closed range.

Set
\[
 J_0=\{a\in J:a_1=0\},\qquad Y=F(J_0).
\]
The subspace \(Y\) is closed. The right shift
\(Ua=(0,a_1,a_2,\ldots)\) is a bijection from \(J\) onto \(J_0\),
and
\[
 \norm{a}_J\le\norm{Ua}_J\le\sqrt2\,\norm{a}_J.
\]
For the lower bound, shift each index in \eqref{q:james} by one.
For the upper bound, the initial zero can contribute at most one
additional term \(\abs{a_j}^2\le\norm{a}_J^2\). Thus
\(Y\cong J_0\cong J\).

Let \(q:C[0,1]\to Q=C[0,1]/Y\) be the quotient map and put
\(g_n=Fs_n\). By \eqref{q:basic} and \eqref{q:embedding}, we obtain
\begin{equation}\label{q:peaks}
 \abs{g_n(t)}\le\eta\quad(0\le t\le\tfrac23),
 \qquad
 g_n(t)=(3t-2)^n\quad(\tfrac23\le t\le1).
\end{equation}
In particular, \(\norm{g_n}_\infty=g_n(1)=1\).
Since \(s_n-s_m\in J_0\), the class
\[
 z=qg_n
\]
does not depend on \(n\). Every element of \(Y\) vanishes at \(1\),
because \((Fa)(1)=a_1\). Consequently,
\[
 \varphi(qf)=f(1)
\]
defines a bounded linear functional on \(Q\) with
\(\norm{\varphi}\le1\). As \(\varphi(z)=1\) and
\(\norm{z}\le\norm{g_n}_\infty=1\), we have
\(\norm{\varphi}=\norm{z}=1\).

Define \(P:Q\to Q\) by \(Pu=\varphi(u)z\). Then \(P^2=P\)
and \(\norm{P}=1\). If \(f\in B_{C[0,1]}\) and
\(\alpha=f(1)\), then, for every \(n\),
\begin{equation}\label{q:representative}
 (\Id_Q-P)qf=q(f-\alpha g_n).
\end{equation}
On \([0,2/3]\), \eqref{q:peaks} gives
\(\abs{f(t)-\alpha g_n(t)}\le1+\eta\). On \([2/3,1]\),
Lemma~\ref{q:peak}, applied to \(h(t)=f((t+2)/3)\), gives
\[
 \limsup_{n\to\infty}
 \sup_{2/3\le t\le1}\abs{f(t)-\alpha g_n(t)}\le1.
\]
It follows that
\[
 \norm{(\Id_Q-P)qf}
 \le\limsup_{n\to\infty}\norm{f-\alpha g_n}_\infty
 \le1+\eta.
\]
For \(u\in B_Q\) and \(\delta>0\), choose a lift \(f\) with
\(qf=u\) and \(\norm{f}_\infty\le1+\delta\). By homogeneity,
\[
 \norm{(\Id_Q-P)u}\le(1+\eta)(1+\delta).
\]
Letting \(\delta\downarrow0\) proves
\(\norm{\Id_Q-P}\le1+\eta\). Hence the rank-one operator
\(-P\) fails the Daugavet equation.

Finally, $Y$ is quasireflexive of order one because $Y\cong J$.
\end{proof}

\section*{Acknowledgments}
The author used OpenAI's GPT-6 Astra to assist with mathematical exploration,
the development and checking of proofs, and the presentation of arguments. The author takes full responsibility for the mathematical content and any
remaining errors.

\end{document}